\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Sharp Bounds and Wasserstein Stability for the Fixed-Rank Balan-Jiang Problem},
  pdfauthor={Yiheng Fang}
}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\Lip}{Lip}
\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\sph}{S^{r-1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\op}{\mathrm{op}}
\newcommand{\dd}{\,d}
\newcommand{\BL}{\mathrm{BL}}
\allowdisplaybreaks[2]
\title{Sharp Bounds and Wasserstein Stability for the\\
Fixed-Rank Balan--Jiang Problem}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
For a real positive semidefinite matrix $A$, let $\gamma_+(A)$ be the
least sum of squared $\ell_1$ norms of the vectors in a decomposition
$A=\sum_j x_jx_j^T$. We determine the sharp upper bound for
$\gamma_+(A)/\sum_{i,j}|A_{ij}|$ over all finite matrix orders at each
rank $3\le r\le 11$. It equals
$r\Gamma(r/2)/(\sqrt{\pi}\,\Gamma((r+1)/2))$.
If the ratio is within $\eps$ of this value, the directions of the
rows of a Gram factor, weighted by row length and symmetrized, are
within $C_r\eps^{1/r}$ of uniform measure in geodesic Wasserstein
distance of order one. For each sufficiently small $\eps>0$, we
construct a finite matrix with deficit at most $\eps$ and distance
at least $a_r\eps^{1/r}/(\log(1/\eps))^2$. The proof uses a spectral
estimate for the factorization dual
and a stability inequality for the spherical cosine transform with
$L^1$ data. An explicit pair of kernels gives both the inverse estimate
and the examples that establish the sharp exponent.
\end{abstract}


\section{Introduction}

The entrywise $\ell_1$ norm of a rank-one positive semidefinite matrix
$xx^T$ is $\|x\|_1^2$. When several such matrices are added, cancellation
can reduce the entrywise norm. The Balan--Jiang problem asks how much of
this loss persists after optimizing the decomposition. For a nonzero
real positive semidefinite matrix $A$ of order $n$, put
\begin{align}
 \gamma_+(A)
   &=\inf\left\{\sum_{j=1}^N\|x_j\|_1^2 \,\middle|\,
         A=\sum_{j=1}^N x_jx_j^T,\quad x_j\in\R^n,\quad N\ge 1\right\},
       \label{eq:cost}\\
 D(A)&=\sum_{i,j=1}^n |A_{ij}|,\qquad
 R(A)=\frac{\gamma_+(A)}{D(A)}. \label{eq:ratio}
\end{align}
Here $\|x\|_1=\sum_i|x_i|$, and $|x|$ denotes Euclidean length.
The triangle inequality gives $R(A)\ge 1$. We study the largest
possible ratio when the rank is fixed and the order is unrestricted.
We also ask which Gram representations give ratios close to this
supremum.

\subsection{The geometric statistic and the main result}

Write $A=VV^T$, where $V$ has $r=\rank A$ columns, and denote its
rows by $v_i^T$. We omit zero rows throughout. Indeed, $A_{ii}=0$
forces the $i$th coordinate of each $x_j$ in \eqref{eq:cost} to vanish.
With $S=\sum_i|v_i|$ and $u_i=v_i/|v_i|$, define the even probability
measure
\begin{equation}\label{eq:measure}
 \mu_A=\frac{1}{2S}\sum_i |v_i|(\delta_{u_i}+\delta_{-u_i})
 \quad\text{on }\sph.
\end{equation}
The Gram matrix determines the norm of every linear combination of
the $v_i$. Thus the correspondence between two such spanning families
extends to an orthogonal map on $\R^r$. In particular, the distance
of $\mu_A$ from uniform measure is intrinsic to $A$.

Let $\sigma_k$ denote uniform probability on $S^{k-1}$, and write
$\sigma=\sigma_r$. On $\sph$ use the geodesic metric
$\rho(x,y)=\arccos(x\cdot y)$. For probabilities $\lambda,\nu$ on
this sphere, let
\[
 W_1(\lambda,\nu)=\inf_{\pi\in\Pi(\lambda,\nu)}
                  \int \rho(x,y)\dd\pi(x,y),
\]
where $\Pi(\lambda,\nu)$ is the set of couplings of the two measures.
Define
\begin{equation}\label{eq:constants}
 c_k=\frac{\Gamma(k/2)}{\sqrt{\pi}\,\Gamma((k+1)/2)},\qquad
 b_k=k c_k,
\end{equation}
and let $\mathcal A_r$ be the class of all finite real positive
semidefinite matrices of rank exactly $r$. The modulus of interest is
\begin{equation}\label{eq:modulus}
 \Omega_r(\eps)=\sup\left\{W_1(\mu_A,\sigma)\,\middle|\,
            A\in\mathcal A_r,\quad R(A)\ge b_r-\eps\right\}.
\end{equation}
All logarithms are natural.

\begin{theorem}\label{thm:main}
For every integer $3\le r\le 11$,
\begin{equation}\label{eq:sup}
 \sup_{A\in\mathcal A_r} R(A)=b_r.
\end{equation}
There exist $a_r,C_r,\eps_r>0$ such that for $0<\eps<\eps_r$,
\begin{equation}\label{eq:bounds}
 \frac{a_r\eps^{1/r}}{(\log(1/\eps))^2}
       \le \Omega_r(\eps)\le C_r\eps^{1/r}.
\end{equation}
Consequently,
\begin{equation}\label{eq:limit}
 \lim_{\eps\downarrow 0}\frac{\log\Omega_r(\eps)}{\log\eps}
 =\frac1r.
\end{equation}
\end{theorem}

For example, the sharp constant at rank three is $3/2$. In each rank
covered by the theorem the supremum is unattained. Equality for a
finite matrix would force $W_1(\mu_A,\sigma)=0$ by the upper bound
for arbitrarily small $\eps$, whereas $\mu_A$ has finite support.

\subsection{Related work}

Balan and Jiang \cite[Cor.~2.5 and Sec.~3]{BalanJiang} proved
$R(A)\le\sqrt n\min\{r,\sqrt n\}$ and developed the duality theory of
a linear program over measures for $\gamma_+$. Bandeira, Mixon, and
Steinerberger \cite[Thm.~1]{BMS} obtained a lower bound of order
$\sqrt n$ for the worst ratio when the rank may vary with $n$.
Their examples are real and the lower bound holds even with complex
factors allowed. Theorem~\ref{thm:main} determines the exact dependence
on rank in the stated range for real factorizations of arbitrary order.

The same number $b_r$ occurs in Rutovitz's formula for the absolute
projection constant of real Euclidean $r$-space
\cite[eq.~(5)]{Defant}. That problem concerns the norms of projections
onto isometric copies of Euclidean space. Here $b_r$ arises by averaging
a quadratic form and a sum of absolute linear forms on the positive
spectral subspace of a dual optimizer.

For a finite signed Borel measure $\zeta$ on $\sph$, the cosine
transform and our convention for functions are
\begin{equation}\label{eq:cosine}
 T\zeta(x)=\int_{\sph}|x\cdot u|\dd\zeta(u),\qquad
 Tf=T(f\sigma).
\end{equation}
We use the homogeneous extension to all $x\in\R^r$.
Rubin \cite{Rubin} gives inversion formulas for spherical cosine
transforms. Quantitative inversion also arises in geometric
reconstruction. For origin-symmetric convex bodies between two fixed
concentric balls centered at zero, Gardner, Kiderlen, and Milanfar
\cite[Prop.~9.2]{GKM} bound the Dudley distance between surface area
measures by any positive power below $2/(r(r+4))$ of the spherical $L^2$
distance between the support functions of their projection bodies,
up to a constant. These support functions are half the cosine
transforms of the surface area measures. Hug, Th\"ale, and Weil
\cite[proof of Thm.~3.3]{HTW} obtain bounded Lipschitz control of
generating measures from uniform control of the corresponding zonoid
support functions.

Our dual constraint gives a nonnegative error with small integral.
This leads to an inverse estimate with $L^1$ data. For clarity we
state the estimate separately. Write
\[
 \|\zeta\|_{\BL}=
  \sup_{\substack{\Lip(f)\le1\\ \|f\|_\infty\le\pi}}
   \left|\int f\dd\zeta\right|,\qquad
 \|\zeta\|_{\mathrm{TV}}=|\zeta|(\sph),
\]
where Lipschitz constants refer to $\rho$. The bound $\pi$ is the
diameter of the sphere.

\begin{theorem}\label{thm:inverse}
For every integer $r\ge3$ and every even finite signed measure $\zeta$
on $\sph$,
\begin{equation}\label{eq:inverse}
 \|\zeta\|_{\BL}\le C_r
    \|\zeta\|_{\mathrm{TV}}^{1-1/r}
    \|T\zeta\|_{L^1(\sigma)}^{1/r}.
\end{equation}
\end{theorem}

\subsection{Proof strategy}

In Section~\ref{sec:rank} we formulate the dual on the range of $A$
and bound its objective in terms of the number of positive eigenvalues. The
strict gap for fewer than $r$ positive eigenvalues is the only step
that requires $r\le 11$. In Section~\ref{sec:ellipsoid} a nearly
optimal ratio yields an ellipsoid with support function $e$ satisfying
\[
 e\le T\mu_A,\qquad
 \|e-c_r\|_\infty\le C_r\sqrt\eps,\qquad
 \|T\mu_A-e\|_{L^1(\sigma)}\le C_r\eps .
\]
Replacing $e$ by $c_r=T\sigma$ at this stage would give only an
$O(\sqrt\eps)$ estimate for the transform error. Instead we represent
$e$ as $T\eta$ and apply \eqref{eq:inverse} to $\mu_A-\eta$.
The remaining term $\eta-\sigma$ is small in total variation.

Section~\ref{sec:kernels} constructs a function concentrated near an
equator whose cosine transform is nonnegative and concentrated near
the two poles. Section~\ref{sec:upper} uses this pair to approximate
Lipschitz tests and prove Theorem~\ref{thm:inverse}. In
Section~\ref{sec:lower} we superpose random rotations of the same
functions. The centered sum has $L^2$ norm bounded below, while
nonnegativity of the transformed kernels controls the minimum of
its cosine transform. Discretization then gives finite examples.

Throughout the proof we write $c=c_r$ and $b=b_r$. The positive
constants $a,C$ may change from line to line and depend only on $r$.

\section{The factorization dual and the sharp rank bound}\label{sec:rank}

\subsection{Spherical averages and normalization}

For $k\ge2$ and $p\in S^{k-1}$, a point with law $\sigma_k$ can be
written as $zp+\sqrt{1-z^2}\,\omega$, with $\omega$ uniform on the
unit sphere in $p^\perp$ and independent of $z$. The density of $z$ is
\begin{equation}\label{eq:slice}
 \alpha_k(1-z^2)^{(k-3)/2},\qquad -1<z<1,\qquad
 \alpha_k=\frac{\Gamma(k/2)}{\sqrt{\pi}\,\Gamma((k-1)/2)}.
\end{equation}
Indeed, transverse lengths scale by $\sqrt{1-z^2}$ in $k-2$
directions and the meridian length element is $dz/\sqrt{1-z^2}$.
The substitution $z^2=t$ in the beta integral gives the normalizer.
In particular $\E|z|=2\alpha_k/(k-1)=c_k$. Thus for $y\in\R^k$,
\begin{equation}\label{eq:av}
 \int |x\cdot y|\dd\sigma_k(x)=c_k|y|,\qquad
 \int xx^T\dd\sigma_k(x)=I_k/k,
\end{equation}
where the second identity follows by reflections and permutations.
Both hold also for $k=1$ with $c_1=1$.

Replacing $V$ by $V/S$ multiplies both costs in \eqref{eq:ratio}
by $S^{-2}$ and preserves $\mu_A$. Henceforth take $S=1$. Put
$\mu=\mu_A$, $h=T\mu$, and $D=D(A)$. Then
\begin{equation}\label{eq:gram}
 h(x)=\sum_i|x\cdot v_i|=\|Vx\|_1,\qquad
 D=\sum_i h(v_i)=\int h\dd\mu.
\end{equation}
For an arbitrary probability $\nu$ on $\sph$, write
$D_\nu=\int T\nu\dd\nu$. We have
\begin{equation}\label{eq:basic}
 1/r\le D_\nu\le1,\qquad \int T\nu\dd\sigma=c.
\end{equation}
For the lower bound use $|u\cdot v|\ge (u\cdot v)^2$ and integrate
twice. The result is at least $\tr(M_\nu^2)\ge1/r$, where
$M_\nu=\int uu^T\dd\nu(u)$ has trace one. The last identity follows
from \eqref{eq:av}.

\subsection{An attained dual on the range}

\begin{lemma}\label{lem:dual}
The infimum in \eqref{eq:cost} is attained by a finite decomposition,
and
\begin{equation}\label{eq:dual}
 \gamma_+(A)=
 \max\left\{\tr Q \,\middle|\, Q=Q^T\in\R^{r\times r},\quad
 x^TQx\le h(x)^2\ \text{for all }x\in\R^r\right\}.
\end{equation}
\end{lemma}

\begin{proof}
Testing a decomposition on $\ker A$ shows that each $x_j$ belongs to
$(\ker A)^\perp=\ran V$. Write $x_j=Vy_j$. Applying a left inverse
of $V$ and its transpose shows that the decomposition condition is
equivalent to $\sum_j y_jy_j^T=I_r$. Its cost is $\sum_j h(y_j)^2$.

In the space of real symmetric $r\times r$ matrices times $\R$,
consider the convex cone of pairs
\[
 (M,t)=\left(\sum_j t_jw_jw_j^T,\ \sum_j t_j h(w_j)^2+s\right),
 \qquad |w_j|=1,\quad t_j,s\ge0,
\]
with finite sums. The cone is closed. In a convergent sequence,
$\sum_j t_j=\tr M$ and $s\le t$ are bounded. The convex hull of
the compact set of pairs $(ww^T,h(w)^2)$ with $|w|=1$ is compact
by Carath\'eodory's theorem. Passing to subsequences in the total
weight, a convex combination, and the slack proves the assertion.
This also covers countable decompositions of finite cost by taking
limits of partial sums.

The slice $M=I_r$ is nonempty by the coordinate basis and has a
minimum last coordinate $t_*$. At the minimum $s=0$, so that
$y_j=\sqrt{t_j}w_j$ realizes the minimum and $t_*=\gamma_+(A)$.
A supporting hyperplane at the boundary point $(I_r,t_*)$ gives a
nonzero linear functional nonnegative on the cone and vanishing
at this point, by homogeneity. Its coefficient on $t$ is nonnegative
by the slack ray. If the coefficient were zero, the functional
would be $\tr(HM)$ for a positive semidefinite $H$ with $\tr H=0$,
a contradiction. Normalize it to $t-\tr(QM)$. The generator
inequalities give feasibility in \eqref{eq:dual}, and vanishing
gives $\tr Q=t_*$. Conversely every feasible $Q$ satisfies
$\tr Q=\sum_j y_j^TQy_j\le\sum_j h(y_j)^2$.
\end{proof}

\subsection{The number of positive eigenvalues}

Let $Q=P-N$ be the decomposition of a dual optimizer into its positive
and negative parts, so $P,N\succeq0$ and $PN=0$. Since the rows of
$V$ span $\R^r$, the minimum of $h$ on the unit sphere is positive.
Its square times $I_r$ is feasible. Hence $\tr Q>0$ and
$k=\rank P\ge1$.

\begin{proposition}\label{prop:gap}
With $s=\tr N/D$ we have
\begin{equation}\label{eq:F}
 R(A)\le b_k\sqrt{1+s}-s\le F(b_k),\qquad
 F(z)=z+\tfrac14\big(\max\{z-2,0\}\big)^2 .
\end{equation}
For $3\le r\le11$, one has $R(A)\le b_r$, and $k<r$ implies
$R(A)<b_r-0.034$.
\end{proposition}

\begin{proof}
Set $d_i=h(v_i)>0$. The row sums of the absolute Gram entries
give a useful contraction,
\begin{equation}\label{eq:contraction}
 \sum_i \frac{v_iv_i^T}{d_i}\preceq I_r .
\end{equation}
Indeed, for the matrix $U$ with rows $v_i^T/\sqrt{d_i}$ and any
$z\in\R^n$,
\[
 |U^Tz|^2
 \le \frac12\sum_{i,j}|v_i\cdot v_j|
        \left(\frac{z_i^2}{d_i}+\frac{z_j^2}{d_j}\right)
 =|z|^2 .
\]
This gives $U^TU\preceq I_r$.

Put $B=P^{1/2}$. As $BQB=P^2$, feasibility at $Bx$ gives
\[
 x^TPx\le |Px|\le h(Bx)\qquad (|x|=1).
\]
Average on the unit sphere in $\ran P$. The left side has mean
$\tr P/k$, and each $Bv_i$ belongs to $\ran P$. By \eqref{eq:av},
\begin{equation}\label{eq:averageP}
 \tr P\le b_k\sum_i|Bv_i|.
\end{equation}
Weighted Cauchy--Schwarz, feasibility at $v_i$, and
\eqref{eq:contraction} yield
\begin{align}
 \left(\sum_i|Bv_i|\right)^2
 &\le D\sum_i\frac{v_i^TPv_i}{d_i} \notag\\
 &\le D\left(D+\tr\left(N\sum_i\frac{v_iv_i^T}{d_i}\right)\right)
 \le D(D+\tr N). \label{eq:weighted}
\end{align}
Subtracting $\tr N$ in \eqref{eq:averageP} and dividing by $D$ proves
the first bound in \eqref{eq:F}. Maximizing $b_k t-t^2+1$ over
$t=\sqrt{1+s}\ge1$ gives the second.

If $k=r$, then $N=0$, so the first inequality suffices.
For $k<r\le11$ we use the following strict lower bounds $l_k$ on
$1000(b_{k+1}-F(b_k))$.
\[
 \begin{array}{c|rrrrrrrrrr}
 k&1&2&3&4&5&6&7&8&9&10\\ \hline
 l_k&273&226&197&177&162&149&131&105&72&34
 \end{array}
\]
To verify the table with rational arithmetic, start with
$b_1=1$, $b_2=4/\pi$ and iterate
$b_{k+2}=(k+2)b_k/(k+1)$ from \eqref{eq:constants}. Use $3.14160$
for $\pi$ in $b_{k+1}$ and $3.14159$ in $F(b_k)$, which is increasing
in $b_k$. These enclosures follow from the tangent addition identity
$\pi=16\arctan(1/5)-4\arctan(1/239)$ by bracketing the first
alternating series with partial sums through indices $5,6$ and the
second through $1,2$, starting at index zero. Since $F(b_k)\ge b_k$,
the table implies monotonicity up to $b_{11}$ and gives the claimed
strict gap.
\end{proof}

\subsection{Finite approximation and sharpness}\label{sec:finite}

We record the discretization argument here for use also in the
stability examples. The kernel $|x\cdot u|$ is $1$-Lipschitz in
each variable on $\sph$. Integrating against a coupling and then
changing the variables one at a time gives
\begin{equation}\label{eq:continuity}
 \|T\lambda-T\nu\|_\infty\le W_1(\lambda,\nu),\qquad
 |D_\lambda-D_\nu|\le 2W_1(\lambda,\nu)
\end{equation}
for any two probabilities, with the supremum taken on the sphere.
Every even probability $\lambda$ has a finite even approximation
$\nu$ with $W_1(\lambda,\nu)\le\delta$ for any $\delta>0$. Map to a
nearest point in a finite geodesic $\delta$-net, breaking ties by index,
and average the resulting coupling with its image under
$(x,y)\mapsto(-x,-y)$. The first marginal remains $\lambda$.

Write such a $\nu$ as $\sum_i w_i(\delta_{u_i}+\delta_{-u_i})/2$,
grouping antipodal atoms with total weights $w_i>0$. If
$m_\nu=\min_{\sph}T\nu>0$, then the $u_i$ span $\R^r$.
The matrix $V$ with rows $w_i u_i^T$ therefore gives
$A=VV^T\in\mathcal A_r$ with $\mu_A=\nu$ and $D(A)=D_\nu$.
By \eqref{eq:dual} the choice $Q=m_\nu^2 I_r$ gives
\begin{equation}\label{eq:scalar}
 R(A)\ge\frac{r m_\nu^2}{D_\nu}.
\end{equation}
Taking $\lambda=\sigma$ gives $m_\nu\ge c-\delta$ and
$D_\nu\le c+2\delta$. As $\delta\downarrow0$, the resulting lower
bound tends to $rc=b$. Together with Proposition~\ref{prop:gap}
this proves \eqref{eq:sup}.

\section{Near equality and the ellipsoid determined by the dual}
\label{sec:ellipsoid}

The dual constraint for a positive definite $Q$ says that the
support function $h$ of the sum of segments $\sum_i[-v_i,v_i]$
dominates the support function $u\mapsto |Q^{1/2}u|$ of the
ellipsoid $Q^{1/2}\{x:|x|\le1\}$. The following proposition separates
the error in this inclusion from the departure of the ellipsoid
from a ball.

\begin{proposition}\label{prop:residual}
Suppose $3\le r\le11$ and $R(A)\ge b-\eps$ for sufficiently small
$\eps>0$. There is an even positive measure $\eta$ on $\sph$ such
that
\begin{equation}\label{eq:residual}
 \|\eta-\sigma\|_{\mathrm{TV}}\le C\sqrt{\eps},\qquad
 T(\mu-\eta)\ge0,\qquad
 \|T(\mu-\eta)\|_{L^1(\sigma)}\le C\eps .
\end{equation}
\end{proposition}

\begin{proof}
For $\eps<0.034$, Proposition~\ref{prop:gap} forces every optimizer
to be positive definite. Fix one, write $B=Q^{1/2}$, and let
$\lambda=\tr Q/r$. Since $h(x)\le 1$ for $|x|=1$, we have
$Q\preceq I_r$. Also \eqref{eq:basic} gives
$\lambda=R(A)D/r\ge(b-\eps)/r^2$.
By \eqref{eq:weighted}, $\int h(Bx)\dd\sigma(x)=c\sum_i|Bv_i|\le cD$.
Consequently
\begin{align}
 &\int \big(h(Bx)-|Qx|\big)\dd\sigma(x)
    +\int \big(|Qx|-x^TQx\big)\dd\sigma(x) \notag\\
 &\hspace{35mm}\le \frac{bD-\tr Q}{r}\le\frac{\eps}{r}.
 \label{eq:twogaps}
\end{align}
Both integrands are nonnegative. We estimate them separately.

For the second integrand use $|Qx|+x^TQx\le2$. In an eigenbasis of
$Q$, with eigenvalues $q_i$, we obtain
\begin{align}
 2\int (|Qx|-x^TQx)\dd\sigma
 &\ge\int \big(|Qx|^2-(x^TQx)^2\big)\dd\sigma \notag\\
 &=\sum_{i<j}(q_i-q_j)^2\int x_i^2x_j^2\dd\sigma
 =\frac{1}{r+2}\sum_i(q_i-\lambda)^2. \label{eq:anisotropy}
\end{align}
Indeed, rotating $x_1$ to $(x_1+x_2)/\sqrt2$ and using sign symmetry
gives $\int x_1^4\dd\sigma=3\int x_1^2x_2^2\dd\sigma$. Expansion of
$(\sum_i x_i^2)^2$ gives the mixed moment $1/(r(r+2))$, and
$\sum_{i<j}(q_i-q_j)^2=r\sum_i(q_i-\lambda)^2$.
Thus $\|Q-\lambda I_r\|_{\op}\le C\sqrt\eps$, where $\|\cdot\|_{\op}$
denotes the Euclidean operator norm. Taking square roots and using
the lower bound on $\lambda$, we obtain, for small enough $\eps$,
\begin{equation}\label{eq:B}
 \|B-\sqrt{\lambda}I_r\|_{\op}\le C\sqrt\eps,\qquad
 aI_r\preceq B\preceq I_r .
\end{equation}

For the first integrand set $w(u)=h(u)-|Bu|\ge0$ and
$\Phi(x)=Bx/|Bx|$. Homogeneity gives
$h(Bx)-|Qx|=|Bx|w(\Phi(x))$. The image of $\sigma$ under $\Phi$
has density
\begin{equation}\label{eq:jacobian}
 J_B(u)=(\det B)^{-1}|B^{-1}u|^{-r}
\end{equation}
relative to $\sigma$. To see this, apply $B$ to a standard Gaussian
and integrate its density in polar coordinates. The change of radial
variable $s'=s|B^{-1}u|$ in the integral of
$s^{r-1}\exp(-s^2|B^{-1}u|^2/2)$ gives the power in
\eqref{eq:jacobian}, with the normalizing constant fixed by $B=I_r$.
Both $J_B$ and $|Bx|$ on the sphere are bounded below by
\eqref{eq:B}. Hence \eqref{eq:twogaps} gives $\int w\dd\sigma\le C\eps$.
Since $\int h\dd\sigma=c$ and $\big||Bu|-\sqrt{\lambda}\big|\le C\sqrt{\eps}$
on the sphere, it follows that
\begin{equation}\label{eq:scalarB}
 |\sqrt{\lambda}-c|\le C\sqrt{\eps},\qquad
 \|B-cI_r\|_{\op}\le C\sqrt{\eps}.
\end{equation}

Define $\eta$ by
\[
 \int f\dd\eta=\frac1c\int |Bx|f(\Phi(x))\dd\sigma(x).
\]
It is even and $T\eta(u)=c^{-1}\int |Bu\cdot x|\dd\sigma(x)=|Bu|$
by \eqref{eq:av}. Thus $T(\mu-\eta)=w$. Finally,
$|Bx|=|B^{-1}\Phi(x)|^{-1}$ and \eqref{eq:jacobian} imply
\[
 \frac{d\eta}{d\sigma}(u)=
 \frac{|B^{-1}u|^{-(r+1)}}{c\det B}.
\]
By \eqref{eq:scalarB}, $\det B=c^r+O(\sqrt\eps)$ and
$|B^{-1}u|=c^{-1}+O(\sqrt\eps)$ uniformly in $u$. The density is
therefore $1+O(\sqrt{\eps})$, proving \eqref{eq:residual}.
\end{proof}

\section{A pair of kernels for the cosine transform}\label{sec:kernels}

In this section and the proof of Theorem~\ref{thm:inverse}, $r\ge3$
is arbitrary. We seek a positive kernel near the poles that has an
explicit inverse under $T$. In the coordinate $t$ below, the absolute
inner product in $T$ becomes an absolute affine function times a
weight. Two integrations by parts then evaluate a one-dimensional
profile at the zero of the affine function. A Gaussian radial average
makes the resulting spherical kernel positive away from the equator.

Set $d=r-1$, $m=r+1$, and $\alpha=\alpha_r$. With
$Z=\int_0^\infty q^{d-1}e^{-q^2/2}\dd q$, define
\begin{equation}\label{eq:profile}
 \psi(v)=Z^{-1}\int_0^\infty q^{d-1}e^{-q^2/2}\cos(qv)\dd q,
 \qquad K=\psi''.
\end{equation}
Gaussian domination permits differentiation of every order, and
integration by parts gives $K(0)=-d$. For $\omega$ uniform on
$S^{d-1}$ we have
\begin{equation}\label{eq:gaussian}
 \E_\omega\psi(y\cdot\omega)=\exp(-|y|^2/2)
 \qquad (y\in\R^d).
\end{equation}
Indeed, a radius of density $Z^{-1}q^{d-1}e^{-q^2/2}$ independent of
$\omega$ gives a standard Gaussian vector in $\R^d$. Its cosine
integral in direction $y$ reduces by rotation to the one-dimensional
Gaussian characteristic function.

Let $L\ge2$ be real and $p,u\in\sph$. Put $z=p\cdot u$,
$t=z/\sqrt{1-z^2}$, and define
\begin{align}
 g_{L,p}(u)&=\frac{(1+t^2)^{m/2}}{2\alpha}K(Lt),
 \label{eq:g}\\
 H_{L,p}(u)&=|z|\exp\left(-\frac{L^2(1-z^2)}{2z^2}\right).
 \label{eq:H}
\end{align}
Set $H_{L,p}=0$ at $z=0$ and extend $g_{L,p}$ continuously to
$z=\pm1$ as justified below. Both kernels are symmetric in $p,u$ and
even in either variable. Let
\[
 M_L=\int H_{L,p}\dd\sigma,\qquad
 \beta_L=\int g_{L,p}\dd\sigma,\qquad
 \delta_p(u)=\arccos|p\cdot u|.
\]
The integrals are independent of $p$ by rotation invariance.

\begin{lemma}\label{lem:kernels}
For all $L\ge2$,
\begin{align}
 Tg_{L,p}&=L^{-2}H_{L,p}\quad\text{on }\sph,\qquad
 \beta_L=\frac{M_L}{cL^2}, \label{eq:pair}\\
 aL^{-(r-1)}&\le M_L\le CL^{-(r-1)},\qquad
 \int\delta_p H_{L,p}\dd\sigma\le CM_L/L. \label{eq:mass}
\end{align}
In signed latitude $\theta=\arcsin z$ one has
\begin{equation}\label{eq:envelope}
 |g_{L,p}(u)|+L^{-1}|\partial_\theta g_{L,p}(u)|
 \le C(1+L|z|)^{-m}\qquad (|z|<1),
\end{equation}
with the value bound valid also at the poles. For all sufficiently
large $L$,
\begin{equation}\label{eq:variance}
 \int (g_{L,p}-\beta_L)^2\dd\sigma\ge a/L .
\end{equation}
\end{lemma}

\begin{proof}
\emph{Decay and behavior at the poles.}
For a polynomial times a Gaussian $F(q)$, repeated integration by
parts on the half-line gives, for $v\ge1$,
\begin{equation}\label{eq:ibp}
 \int_0^\infty F(q)e^{ivq}\dd q
 =\sum_{j=0}^{n-1}\frac{(-1)^{j+1}F^{(j)}(0)}{(iv)^{j+1}}
   +O\left(v^{-n}\|F^{(n)}\|_{L^1(0,\infty)}\right).
\end{equation}
All boundary terms at infinity vanish. For $K$ take the real part
with $F(q)=-q^r e^{-q^2/2}/Z$ and $n=r+2$. For $K'$ use $iqF(q)$
and $n=r+3$. The derivatives at zero vanish up to orders $r-1$ and
$r$, respectively, and $(iqF)^{(r+1)}(0)=i(r+1)F^{(r)}(0)$.
Thus for a real constant $A_0$, possibly zero,
\begin{align}
 K(v)&=A_0v^{-m}+O(v^{-m-1}),\notag\\
 K'(v)&=-m A_0v^{-m-1}+O(v^{-m-2}). \label{eq:decay}
\end{align}
Likewise the initial powers $q^{d-1}$ and $q^d$ in the integrals
for $\psi,\psi'$ give $\psi(v)=O(v^{-d})$ and
$\psi'(v)=O(v^{-d-1})$. Parity gives the corresponding estimates
at $-\infty$.

For $|t|\le1$, we have $t=\tan\theta$, $dt/d\theta=1+t^2$ and
$|t|\ge|z|$. The product rule in \eqref{eq:g} now gives
\eqref{eq:envelope} from \eqref{eq:decay} and boundedness on compact
intervals. For $t\ge1$ set $J(v)=v^mK(v)$. The leading terms in
$J'$ cancel by \eqref{eq:decay}, so $J(v)\to A_0$ and
$J'(v)=O(v^{-2})$. The expression
\[
 2\alpha g_{L,p}(u)=L^{-m}(1+t^{-2})^{m/2}J(Lt)
\]
has a limit as $t\to\infty$ and its latitude derivative has magnitude
at most
\[
 CL^{-m}(1+t^2)\big(t^{-3}+L(Lt)^{-2}\big)\le CL^{-m}.
\]
Reflection handles $t\le-1$. This proves continuity and
\eqref{eq:envelope}.

\emph{The transform identity.}
For $x=sp+y$ on $\sph$, with $y\perp p$, write
$u=(tp+\omega)/\sqrt{1+t^2}$ in \eqref{eq:slice}.
The density of $t$ is $\alpha(1+t^2)^{-r/2}$. The powers of $1+t^2$
from this density, the absolute inner product, and \eqref{eq:g}
cancel, giving
\begin{equation}\label{eq:affine}
 Tg_{L,p}(x)=\tfrac12\E_\omega
       \int_{\R}|st+y\cdot\omega|K(Lt)\dd t .
\end{equation}
The integral converges absolutely by \eqref{eq:decay}. For $s\ne0$
split at $t_0=-y\cdot\omega/s$ and use
$K(Lt)=L^{-2}(d/dt)^2\psi(Lt)$. Integrating by parts twice on each
half-line gives
\[
 \int_{\R}|st+y\cdot\omega|K(Lt)\dd t
    =2|s|L^{-2}\psi(Lt_0).
\]
Indeed, the absolute affine factor vanishes at $t_0$ and its slope
jumps by $2|s|$ there. The decay of $\psi,\psi'$ removes all terms
at infinity. Averaging by \eqref{eq:gaussian} gives
$L^{-2}|s|\exp(-L^2|y|^2/(2s^2))$ in \eqref{eq:affine}.
If $s=0$, the integral vanishes since $\int_{\R} K(Lt)\dd t=0$.
This proves the first identity in \eqref{eq:pair}. Integrating it
over $x$ and using \eqref{eq:av} proves the second.

\emph{Mass, first moment, and variance.}
With $\delta=\delta_p(u)$ the two integrals in \eqref{eq:mass} are
\[
 2\alpha\int_0^{\pi/2}
 \delta^j\cos\delta\, e^{-L^2\tan^2\delta/2}
 \sin^{r-2}\delta\dd\delta,\qquad j=0,1 .
\]
Since $\sin\delta\le\delta\le\tan\delta$, these are bounded above
by $CL^{-(r-1+j)}$. On $[0,1/L]$ we have $\cos\delta\ge1/2$,
$\tan\delta\le2\delta$ and $\sin\delta\ge2\delta/\pi$. Integration
there gives the lower bound for $M_L$. Finally, since $K(0)=-d$,
we have $K(Lt)\le-d/2$ on the belt $|z|\le a_0/L$ for a sufficiently
small fixed $a_0>0$. This belt has measure at least $a/L$ by
\eqref{eq:slice}. On it $g_{L,p}\le-d/(4\alpha)$, whereas
$\beta_L>0$ by \eqref{eq:pair}. This proves \eqref{eq:variance}.
\end{proof}

\section{Inversion and the upper stability bound}\label{sec:upper}

\subsection{Approximation of Lipschitz tests}

\begin{lemma}\label{lem:approx}
For every even $f$ on $\sph$ with $\Lip(f)\le1$ and
$\|f\|_\infty\le\pi$, and every $L\ge2$, there is a continuous
function $U_L$ on $\sph$ such that
\begin{equation}\label{eq:approx}
 \|TU_L-f\|_\infty\le C/L,\qquad
 \|U_L\|_\infty\le CL^{r-1}.
\end{equation}
\end{lemma}

\begin{proof}
Let
\[
 U_L(u)=\frac{L^2}{M_L}\int g_{L,p}(u)f(p)\dd\sigma(p).
\]
The kernel is continuous, and Fubini's theorem and \eqref{eq:pair}
give
\[
 TU_L(x)=\frac1{M_L}\int H_{L,p}(x) f(p)\dd\sigma(p).
\]
By symmetry the kernel in this integral has mass $M_L$. Evenness
gives $|f(p)-f(x)|\le\arccos|p\cdot x|$, so the first moment bound
in \eqref{eq:mass} proves the approximation estimate.

To bound $U_L$, fix $u$ and let
$F_u(z)=\E_\omega f(zu+\sqrt{1-z^2}\,\omega)$ in the coordinates
of \eqref{eq:slice}. Pairing points with the same $\omega$ yields
\[
 |F_u(z)-F_u(0)|\le\arcsin|z|\le\pi|z|/2 .
\]
Since $g_{L,p}(u)$ depends only on $z=p\cdot u$, the constant
$F_u(0)$ contributes exactly $\beta_L F_u(0)$ to the unscaled
integral. The density in \eqref{eq:slice} is bounded for $r\ge3$.
Thus \eqref{eq:envelope} gives
\[
 \left|\int g_{L,p}(u)f(p)\dd\sigma(p)\right|
 \le\pi\beta_L+C\int_0^1 z(1+Lz)^{-m}\dd z
 \le CL^{-2},
\]
using $m>2$ and \eqref{eq:pair}. Multiplication by $L^2/M_L$
proves the second bound by \eqref{eq:mass}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:inverse}]
Put $M=\|\zeta\|_{\mathrm{TV}}$ and $E=\|T\zeta\|_{L^1(\sigma)}$.
Replacing $f$ by its even part preserves its integral against $\zeta$
and respects both test bounds. By Lemma~\ref{lem:approx} and the
symmetry of the cosine kernel,
\begin{align*}
 \left|\int f\dd\zeta\right|
 &\le M\|f-TU_L\|_\infty+
             \left|\int U_L\,T\zeta\dd\sigma\right|\\
 &\le C(M/L+E L^{r-1}).
\end{align*}
If $E=0$, send $L$ to infinity. Otherwise $E\le M$, so that
$L=2(M/E)^{1/r}$ is admissible and gives \eqref{eq:inverse}.
\end{proof}

\subsection{Passage to transport}

We recall the Kantorovich--Rubinstein formula in the normalization
used here,
\begin{equation}\label{eq:KR}
 W_1(\lambda,\nu)=\sup_{\Lip(f)\le1}\int f\dd(\lambda-\nu)
                  =\|\lambda-\nu\|_{\BL}
\end{equation}
for probabilities on $\sph$. The second equality follows by subtracting
the value of $f$ at a fixed point and using the diameter bound.
For completeness, integrating $f(x)-f(y)\le\rho(x,y)$ over a
coupling proves one direction of the first equality.

For the converse, first take both measures supported on a common
finite set $\{p_i\}$ and write $d_{ij}=\rho(p_i,p_j)$. Finite
linear programming duality for the transport array gives, for
each $t$ below the minimum cost, numbers $a_i,b_j$ satisfying
\[
 a_i+b_j\le d_{ij},\qquad
 \sum_i a_i\lambda(\{p_i\})+\sum_j b_j\nu(\{p_j\})>t .
\]
Indeed, the array constraints prescribe row and column sums and
nonnegative entries, with the product coupling feasible and the
cost bounded below. The function
$f(x)=\min_j(\rho(x,p_j)-b_j)$ is $1$-Lipschitz and satisfies
$a_i\le f(p_i)\le-b_i$, proving the finite assertion.
For general probabilities map both to a common finite geodesic
$\delta$-net as in Section~\ref{sec:finite}. A coupling of the
images lifts by replacing each positive entry with that weight times
the product of the normalized restrictions to the two corresponding
cells. The cost increases by at most $2\delta$. Each test integral
against the difference changes by at most $2\delta$. Letting
$\delta\downarrow0$ proves \eqref{eq:KR}.

Now suppose $3\le r\le11$ and $R(A)\ge b-\eps$. For the measure
$\eta$ from Proposition~\ref{prop:residual} we have
$\|\mu-\eta\|_{\mathrm{TV}}\le 2+C\sqrt\eps$. Applying
Theorem~\ref{thm:inverse} gives
\begin{align}
 W_1(\mu,\sigma)
 &\le \|\mu-\eta\|_{\BL}+\|\eta-\sigma\|_{\BL}\notag\\
 &\le C\eps^{1/r}+\pi\|\eta-\sigma\|_{\mathrm{TV}}
 \le C\eps^{1/r} . \label{eq:upper}
\end{align}
Here the normalization of the test in \eqref{eq:KR} precedes the
splitting of $\mu-\sigma$, since $\eta$ need not have mass one.
This proves the upper bound in \eqref{eq:bounds}.

\section{Near-extremizers with large transport distance}\label{sec:lower}

We now take $L$ to be a sufficiently large integer. Each
$g_{L,p}$ has size of order one on a belt of measure comparable
to $1/L$. Summing $L$ independent rotations gives a centered
function with expected squared $L^2$ norm bounded below. We also
need uniform bounds on its size and its variation to use it both as
a density perturbation and as a transport test.

\subsection{Choice of axes}

\begin{lemma}\label{lem:axes}
For every sufficiently large integer $L$ there are
$p_1,\ldots,p_L\in\sph$ such that
\[
 G(u)=\sum_{j=1}^L\big(g_{L,p_j}(u)-\beta_L\big)
\]
satisfies, with $C_0\ge1$ independent of $L$,
\begin{equation}\label{eq:G}
 \|G\|_\infty\le C_0\log L,\qquad
 \Lip(G)\le C_0 L\log L,\qquad
 \int G^2\dd\sigma\ge a .
\end{equation}
\end{lemma}

\begin{proof}
Choose the $p_j$ independently with law $\sigma$. Consider
\[
 Y(u)=\sum_{j=1}^L (1+L|p_j\cdot u|)^{-m}.
\]
For fixed $u$, each summand $X$ lies in $[0,1]$ and has
$\E X\le C/L$ by \eqref{eq:slice}. Convexity yields
$\E e^X\le1+(e-1)\E X$, hence $\E e^{Y(u)}\le e^C$ by independence.
A Euclidean $1/L$-net $\mathcal N$ of $\sph$ can be chosen with
at most $(1+2L)^r$ points. Indeed, balls of radius $1/(2L)$ about
a maximal separated set have disjoint interiors and lie in the ball
of radius $1+1/(2L)$ about the origin. Markov's inequality and a
union bound give
\[
 \Prob\left\{\max_{u_0\in\mathcal N}Y(u_0)>(r+6)\log L\right\}
 \le (1+2L)^r e^C L^{-(r+6)}\le CL^{-6}.
\]
If $|u-u_0|\le1/L$ then
$1+L|p_j\cdot u_0|\le 2(1+L|p_j\cdot u|)$ for every $j$.
Thus outside this exceptional event,
\begin{equation}\label{eq:overlap}
 \sup_{u\in\sph}Y(u)\le 2^m(r+6)\log L.
\end{equation}
By \eqref{eq:envelope} and $L\beta_L\le C$ this gives the first
bound of \eqref{eq:G}.

For the second, take any nonconstant unit-speed minimizing geodesic
$u(s)$. Each latitude $\pi/2-\rho(p_j,u(s))$ is $1$-Lipschitz in $s$.
The profile in \eqref{eq:envelope} is continuous on the closed
latitude interval with bounded derivative in the interior, hence
Lipschitz. Its composition with the latitude is absolutely continuous.
Away from the finitely many visits to the poles, the chain rule
bounds the absolute derivative of the $j$th summand almost everywhere
by $CL(1+L|p_j\cdot u(s)|)^{-m}$. Summing and integrating along
the geodesic gives $\Lip(G)\le CL\sup Y$.

Finally, for each fixed $u$, symmetry of the kernel and
\eqref{eq:variance} show that the summands in $G(u)$ are independent
with mean zero and variance at least $a/L$. It follows that
$\E\int G^2\dd\sigma\ge a$. For every choice of axes
$\|G\|_\infty\le CL$ by \eqref{eq:envelope} and \eqref{eq:pair}.
The contribution from the exceptional event to this expectation is
at most $CL^2L^{-6}$. For large $L$ some choice satisfying
\eqref{eq:overlap} therefore has $\int G^2\dd\sigma\ge a/2$.
Adjusting constants proves \eqref{eq:G}.
\end{proof}

\subsection{Positive densities and a one-sided estimate}

Fix the axes in Lemma~\ref{lem:axes} and set
\begin{equation}\label{eq:density}
 \tau=\frac{1}{2C_0\log L},\qquad
 d\mu_L=(1+\tau G)\dd\sigma .
\end{equation}
The measure $\mu_L$ is even and has mass one because each summand of
$G$ is even and centered. Its density lies between $1/2$ and $3/2$.
The test $G/(C_0L\log L)$ in \eqref{eq:KR} yields
\begin{equation}\label{eq:lowercontinuous}
 W_1(\mu_L,\sigma)\ge
 \frac{\tau}{C_0 L\log L}\int G^2\dd\sigma
 \ge \frac{a}{L(\log L)^2}.
\end{equation}

Write $h_L=T\mu_L$. The transform pair \eqref{eq:pair} gives the
exact identity
\begin{equation}\label{eq:peaks}
 h_L-c=\frac{\tau}{L^2}
       \left(\sum_{j=1}^L H_{L,p_j}-L M_L\right)
 \quad\text{on }\sph.
\end{equation}
Each $H_{L,p_j}$ is nonnegative with integral $M_L$. Thus
\begin{align}
 \min_{\sph} h_L&\ge c-\tau M_L/L\ge c-CL^{-r},
 \label{eq:min}\\
 \int |h_L-c|\dd\sigma&\le 2\tau M_L/L\le CL^{-r}.
 \label{eq:lone}
\end{align}
The density bound in \eqref{eq:density} now gives
\begin{equation}\label{eq:den}
 D_{\mu_L}\le c+\tfrac32\int |h_L-c|\dd\sigma\le c+CL^{-r}.
\end{equation}
The distinction between \eqref{eq:min} and \eqref{eq:lone} matters
here. Large positive values near the poles do not reduce the
feasible scalar in \eqref{eq:scalar}, and their integrated
contribution suffices to control the denominator.

\subsection{Finite examples at every small deficit}

Apply Section~\ref{sec:finite} with $\lambda=\mu_L$ and
$\delta=L^{-r}$ to obtain a finite even probability $\nu_L$.
Equations \eqref{eq:continuity}, \eqref{eq:min}, and \eqref{eq:den}
give
\begin{equation}\label{eq:finite}
 m_{\nu_L}\ge c-CL^{-r}>0,\qquad D_{\nu_L}\le c+CL^{-r}.
\end{equation}
By \eqref{eq:KR} and \eqref{eq:lowercontinuous},
\begin{equation}\label{eq:finiteW}
 W_1(\nu_L,\sigma)\ge W_1(\mu_L,\sigma)-L^{-r}
       \ge\frac{a}{L(\log L)^2}
\end{equation}
after decreasing $a$, since $L^{1-r}(\log L)^2\to0$.
In particular, \eqref{eq:finite} ensures that the Gram construction
has rank exactly $r$. It produces $A_L$ with $\mu_{A_L}=\nu_L$ and
\begin{equation}\label{eq:near}
 R(A_L)\ge\frac{r m_{\nu_L}^2}{D_{\nu_L}}
 \ge\frac{r(c-CL^{-r})^2}{c+CL^{-r}}\ge b-C_1 L^{-r}
\end{equation}
for a fixed $C_1\ge1$. The last step follows from
$c-(c-t)^2/(c+t)=(3ct-t^2)/(c+t)\le3t$ for $0\le t<c$.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
The supremum was proved in Section~\ref{sec:finite}, and
\eqref{eq:upper} gives the upper estimate. Given sufficiently small
$\eps>0$, take $L=\lceil(C_1/\eps)^{1/r}\rceil$. By \eqref{eq:near}
the matrix $A_L$ is admissible in \eqref{eq:modulus}.
Since $L\le2(C_1/\eps)^{1/r}$ and $\log L\le C\log(1/\eps)$,
\eqref{eq:finiteW} gives the lower bound in \eqref{eq:bounds}.
Taking logarithms yields
\[
 \log\Omega_r(\eps)=\frac1r\log\eps+
                 O\big(1+\log\log(1/\eps)\big),
\]
which proves \eqref{eq:limit}.
\end{proof}

\section{Discussion}\label{sec:discussion}

The two logarithmic factors in \eqref{eq:lowercontinuous} come from
the two uses of \eqref{eq:overlap}. One ensures positivity of the
perturbed density, and the other makes the transport test
$1$-Lipschitz. Determining whether $\Omega_r(\eps)$ is comparable
to $\eps^{1/r}$ up to constants remains open. The examples already
rule out every larger exponent. They also show that the exponent
in Theorem~\ref{thm:inverse} is optimal for every $r\ge3$. Indeed,
$\zeta=\mu_L-\sigma$ has bounded total variation, and
\eqref{eq:lowercontinuous} and \eqref{eq:lone} preclude a bound by
$C\|T\zeta\|_{L^1(\sigma)}^\xi$ for any $\xi>1/r$.

The rank restriction enters through the comparison in
Proposition~\ref{prop:gap}. At the next rank the same recurrence
gives $F(b_{11})>b_{12}$, so \eqref{eq:F} alone cannot exclude an
optimizer with eleven positive eigenvalues in dimension twelve.
An extension of the matrix argument beyond rank eleven would require
further control of the dual optimizer.

\bibliographystyle{unsrt}
\bibliography{refs}

@misc{BalanJiang,
  author = {Balan, Radu and Jiang, Fushuai},
  title = {Factorization of positive-semidefinite operators with absolutely summable entries},
  year = {2026},
  note = {arXiv preprint, version 3. \href{https://arxiv.org/abs/2409.20372v3}{arXiv:2409.20372v3}}
}

@article{BMS,
  author = {Bandeira, Afonso S. and Mixon, Dustin G. and Steinerberger, Stefan},
  title = {A lower bound for the {Balan--Jiang} matrix problem},
  journal = {Appl. Comput. Harmon. Anal.},
  volume = {73},
  year = {2024},
  note = {Art. no. 101696. \href{https://doi.org/10.1016/j.acha.2024.101696}{doi:10.1016/j.acha.2024.101696}}
}

@misc{Defant,
  author = {Defant, Andreas and Galicer, Daniel and Mansilla, Mart{\'i}n and
            Masty{\l}o, Mieczys{\l}aw and Muro, Santiago},
  title = {Minimal projections onto spaces of polynomials on real {Euclidean} spheres},
  year = {2026},
  note = {arXiv preprint, version 4. \href{https://arxiv.org/abs/2405.12123v4}{arXiv:2405.12123v4}}
}

@misc{Rubin,
  author = {Rubin, Boris},
  title = {The {Fourier} transform approach to inversion of {$\lambda$}-cosine and {Funk} transforms on the unit sphere},
  year = {2020},
  note = {\href{https://arxiv.org/abs/2005.03607}{arXiv:2005.03607}}
}

@article{GKM,
  author = {Gardner, Richard J. and Kiderlen, Markus and Milanfar, Peyman},
  title = {Convergence of algorithms for reconstructing convex bodies and directional measures},
  journal = {Ann. Statist.},
  volume = {34},
  number = {3},
  pages = {1331--1374},
  year = {2006}
}

@article{HTW,
  author = {Hug, Daniel and Th{\"a}le, Christoph and Weil, Wolfgang},
  title = {Intersection and proximity of processes of flats},
  journal = {J. Math. Anal. Appl.},
  volume = {426},
  pages = {1--42},
  year = {2015}
}
\end{document}